\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor}
\usepackage{microtype}
\definecolor{ink}{HTML}{152D38}
\definecolor{pine}{HTML}{00645F}
\definecolor{clay}{HTML}{8A431E}
\usepackage[unicode,colorlinks=true,urlcolor=pine,linkcolor=pine]{hyperref}
\hypersetup{pdftitle={Notes on Congruence Levels in Goel's Theorem B},pdfauthor={Huimin Zheng}}
\title{Notes on Congruence Levels in Goel's Theorem B}
\author{Huimin Zheng}
\date{19 December 2026}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -1ex minus -.2ex}{.9ex}{\sffamily\bfseries\Large\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.6ex minus -.1ex}{.35ex}{\sffamily\bfseries\normalsize\color{pine}}}
\makeatother
\newcommand{\aside}[1]{\par\begingroup\small\color{clay}\leftskip=10pt\rightskip=7pt\noindent\llap{\rule[-1pt]{1.5pt}{8pt}\hskip8.5pt}#1\par\endgroup}
\begin{document}
\color{ink}
{\sffamily\bfseries\fontsize{20}{24}\selectfont Notes on Congruence Levels in Goel's Theorem B\par}
{\sffamily Huimin Zheng\quad\href{https://orcid.org/0009-0004-8605-2713}{\small ORCID 0009-0004-8605-2713}\hfill 19 December 2026\par}
\aside{Research notes. OpenAI Codex and AI subagents developed, wrote and cross-checked the arguments. No part has been checked and understood by a human at submission.}

\section*{1. How many levels of torsion do we need?}

The starting point for these notes is the existence of a uniform congruence level in \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L704-L734}{Goel's Theorem B}. For one abelian surface, we can ask how many levels of torsion we need to see. With a hundred surfaces there is another question. If we can move each pair independently, can a relation involving all of them still appear on the hundredth surface?

Let \(K\) be a number field of degree at most \(d\). Let \(A_1,\ldots,A_r\) be pairwise geometrically nonisogenous abelian surfaces over \(K\), each with geometric endomorphism ring \(\mathbf Z\). Give each \(T_\ell A_i\) the alternating form coming from a polarization over \(K\). Let \(S_{i,\ell}(n)\) consist of the integral automorphisms preserving this form and congruent to the identity modulo \(\ell^n\). Level zero means the entire symplectic group on this lattice. Write
\[
 S_\ell(n)=\prod_i S_{i,\ell}(n).
\]
Let \(\mathcal G\) be the adelic group of integral symplectic similitudes with a common multiplier across the factors. Denote the joint adelic Galois image by \(\Gamma\subseteq\mathcal G\), its closed commutator subgroup by \(\Delta=\overline{[\Gamma,\Gamma]}\), and the projection of \(\Delta\) at \(\ell\) by \(\Delta_\ell\).

\subsection*{The quantity to estimate}

Using the arithmetic inputs below, we give a choice of a positive integer \(M\) satisfying
\[
 \prod_\ell S_\ell(v_\ell M)\ \subseteq\ \Delta,\qquad
 \log M\le (2d)^C\log(2r)
\]
for an effectively computable absolute constant \(C\). Thus at the indicated depths we can prescribe the symplectic transformations independently for every surface and prime. For fixed \(d\), the bound on \(M\) is polynomial in \(r\). For the group index, the conclusion is \(\log[\mathcal G:\Gamma]=O_d(r\log(2r))\). The constants are far too large for calculations on an individual surface.

Three questions guide the calculation. How well can we see Hodge--Tate weights at finite precision? How does the absence of a complex solution force an integral contradiction? Finally, how much precision do we lose in passing from pairs to all the factors? This last question makes sense even for abstract closed subgroups.

\section*{2. Starting with one or two surfaces}

Fix a prime \(\ell\), normalize \(v=v_\ell\) by \(v(\ell)=1\), and take a subfamily of size \(s=1\) or \(2\). Write \(O=\mathbf Z_\ell\), \(V=\bigoplus_{i=1}^s M_4(O)\), \(H\) for the joint \(\ell\)-adic image of this subfamily, and \(U\) for its kernel of reduction modulo \(\ell^2\). Passing to \(U\) makes logarithms available even at \(\ell=2\). The corresponding field extension has degree at most \(\ell^{32s}\). Put
\[
 a=\operatorname{ack}(6,11),\qquad X(D)=(aD)^a,\qquad
 h=1+\lfloor\log_\ell X(d\ell^{64})\rfloor .
\]
We use the \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/AbelianVarietyFoundations/IsRiemannForm.lean#L9}{convention for the bound} of Alp\"oge, Anonymous and Claude, with dimension two throughout.

\subsection*{Large projections can still leave a graph}

Let \(R=\operatorname{span}_O U\), an algebra, and write \(R_i\) for its projection to the \(i\)-th block. We use \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/UniformTorsionBounds/GeometricPoint.lean#L42-L54}{three components} of the \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/UniformTorsionBounds/TorsionConjecture.lean#L109-L116}{uniform bounds in Project 01}. The isogeny bound gives a small isogeny \(A_i\to A_i^\vee\). It differs from a polarization by a rational factor since \(\operatorname{End}^0_{\bar K}A_i=\mathbf Q\), so it defines the same symplectic group. By the perfect Weil pairing the valuation of the determinant of the resulting form is the valuation of the isogeny degree. Removing the common power of \(\ell\) gives an integral alternating matrix \(J_i\) with a unit entry and \(v(\det J_i)\le h\).

Since the endomorphisms are scalars, the bound for spanning their commutant gives \(R_i\supseteq\ell^h M_4(O)\). The multiplier can vary from level to level. At each level remove its unit part and multiply up to \(\ell^h\), then use closedness of \(R_i\). On the other hand the two surfaces are geometrically simple and nonisogenous. The finite-level Tate bound therefore kills every equivariant map between the two blocks modulo any power of \(\ell\) upon multiplication by \(\ell^h\).

\subsection*{Reading one column at a time}

Suppose for \(s=2\) that every \((x,0)\in R\) has \(x\equiv0\bmod\ell^{2h+1}\). Then we can define
\[
 \Phi(Y)=x\bmod\ell^{2h+1}\qquad\text{whenever }(x,\ell^hY)\in R .
\]
This map is \(O\)-linear and equivariant for left multiplication by \(U\). Inserting a single input column and reading any output column gives an equivariant map between the two torsion modules at level \(2h+1\). Thus \(\ell^h\Phi=0\), whereas \(\Phi(I)=\ell^h I\) leaves us one level short of vanishing.

Consequently some \((x,0)\in R\) has an entry of \(x\) of valuation at most \(2h\). Multiply on the left and right by lifts of \(\ell^h\) times matrix units, then exchange the blocks and repeat. This gives
\[
 R\supseteq\ell^{4h}V .
\]
For one block we already have the stronger bound above. The degree of the small isogeny and all the finite-level multipliers used here are bounded by \(X(d\ell^{64})\).

\section*{3. How much precision does a cyclotomic twist cost?}

Let \(F/\mathbf Q_\ell\) have degree \(D\le d\), and let \(\chi\) be the cyclotomic character. We take the valuation of a vector to be the minimum of the valuations of its coordinates. For \(x\in\mathbf C_\ell\) and a nonzero integer \(k\), we want to check the implication
\[
 v(\sigma x-\chi(\sigma)^kx)\ge A\quad(\sigma\in G_F)
 \quad\Longrightarrow\quad v(x)\ge A-5-v_\ell(kD).
\]
Could we drop the last term? Take \(F=\mathbf Q_\ell(\mu_{\ell^m})\), \(m\ge2\), and \(x=1\). The best uniform precision on the left is exactly \(m+v_\ell(k)\), yet \(v(x)=0\). We need to allow for both the field degree and the weight of the twist.

\subsection*{Descent and the choice of a cyclotomic layer}

Suppose \(x\ne0\) and, for a contradiction, \(t=A-v(x)>5+v_\ell(kD)\). Using representatives \(s\) for the left cosets in \(G_{\mathbf Q_\ell}/G_F\), put
\[
 y=\prod_s\chi(s)^{-k}s(x),\qquad K'=kD .
\]
For \(\tau\in G_{\mathbf Q_\ell}\), write \(\tau s=s'g\) with \(g\in G_F\). The factors have equal valuation, the multipliers combine to give \(\chi(\tau)^{K'}\), and the relative error still has valuation at least \(t\). Thus
\(v(\tau y-\chi(\tau)^{K'}y)\ge v(y)+t\).
This works even when \(F/\mathbf Q_\ell\) is nonnormal.

Take \(m=\lceil t\rceil\) and \(F_j=\mathbf Q_\ell(\mu_{\ell^j})\). The twist is trivial modulo \(\ell^m\) on \(G_{F_m}\). Applying \href{https://www.numdam.org/item/10.5802/aif.2548.pdf#page=3}{the zeroth layer of Le Borgne's Theorem 1.7} with strict threshold \(v(y)+t-1\), we get \(z\in F_m\) with \(v(z-y)>v(y)+t-2\).

\subsection*{Why the losses from normalized traces do not accumulate}

Choose \(\tau\) with \(\chi(\tau)=1+\ell^2\) and put \(u=(1+\ell^2)^{K'}\). The normalized trace \(R_j:F_m\to F_j\) sends each power of \(\zeta_{\ell^m}\) either to itself or to zero, so it preserves integrality. For any nonzero \(w\), divide by \(\ell^{\lfloor v(w)\rfloor}\) before taking the trace. The loss is at most one unit of valuation. Split \(z\) into \(R_2z\) and the terms \((R_j-R_{j-1})z\) for \(3\le j\le m\). Each projection acts directly on \(z\) and commutes with \(\tau\). Since \(v(z)=v(y)\), each summand \(w\) satisfies
\(v((\tau-u)w)\ge v(z)+t-3\).

On the bottom layer we divide by \(1-u\) at a cost of \(2+v_\ell(K')\). On a higher layer set \(q=\ell^{j-3}\). The polynomial \(f(X)=\sum_{i=0}^{\ell-1}X^{iq}\) satisfies \(f(\tau)w=0\), since \(\tau^q\) generates \(\operatorname{Gal}(F_j/F_{j-1})\) and \(w\) has trace zero there. Lifting the exponent gives \(v(f(u))=1\). As \(X-u\) divides \(f(X)-f(u)\) over \(\mathbf Z_\ell\), each higher summand has valuation at least \(v(z)+t-4\). Every summand now has valuation strictly greater than that of their sum \(z\), a contradiction. The choice \(1+\ell^2\) includes the prime \(2\).

\section*{4. What denominators appear in a weight basis?}

Take \(F=K_v\) at a place \(v\mid\ell\). Dualizing \href{https://math.stanford.edu/~conrad/papers/notes.pdf#page=13}{Faltings's Hodge--Tate decomposition} in degree one gives two columns of weight zero and two of weight one for the covariant Tate module. We need a bound on the inverse of the change-of-basis matrix. Write
\[
 \rho(\sigma)\sigma P=P D_\sigma,\qquad
 D_\sigma=\operatorname{diag}(1,1,\chi(\sigma),\chi(\sigma)).
\]
In the solution space for each weight, choose an \(\mathcal O_F\)-basis of its intersection with \(\mathcal O_{\mathbf C_\ell}^4\). This is a full lattice since any invertible two-by-two minor of a basis matrix bounds the denominators of the coefficients. Assemble the four columns \(u_j\) into the integral matrix \(P\) and put \(h_j=v(u_1\wedge\cdots\wedge u_j)\).

\subsection*{Where the two losses occur}

Let \(U'\) consist of the first \(j-1\) columns. Choose a maximal minor of least valuation and solve \(U'\lambda=u_j\) on its rows. Expanding after adjoining one more row gives \(v(u_j-U'\lambda)\ge h_j-h_{j-1}\). Write \(a_i\) for the column weights. Applying the semilinear action and solving for the coefficients once more gives
\[
 v(\sigma\lambda_i-\chi(\sigma)^{a_j-a_i}\lambda_i)
       \ge h_j-2h_{j-1},\qquad (a_i)=(0,0,1,1).
\]
For equal weights, ordinary Ax approximation lets us replace \(\lambda_i\) by an element of \(F\) at a cost of at most \(2\). For different weights, part 3 lets us replace it by zero at a cost of at most \(c=5+\lfloor\log_\ell d\rfloor\). If the resulting difference still had valuation at least one, dividing it by \(\ell\) would leave a vector in the lattice of weight \(a_j\) with coordinate \(1/\ell\) along the new basis vector. This is impossible. Applying the same observation to \(u_1\) and then proceeding successively gives
\[
 h_1<1,\qquad h_2<5,\qquad h_3<11+c,\qquad h_4<23+3c=b .
\]
In particular, \(v(P^{-1})\ge-b\). Here and below the valuation of a matrix is the minimum valuation of its entries.

\subsection*{Comparing coordinates of different weights}

Suppose \(A\subset V\) is a direct summand of rank \(1\le k\le19\) stable under conjugation modulo \(\ell^T\). Let \(x\) be the wedge of a basis of \(A\). Pass to the weight basis in each block, writing \(y=(\bigwedge^k\operatorname{Ad}P^{-1})x\) with \(P\) now block diagonal. In this basis \(E_{ab}\) has weight \(a_a-a_b\), and the weight \(\omega_i\) of a wedge coordinate is the sum of the weights of its factors. Let \(\epsilon_\sigma\) be a unit lifting the action on the stable line modulo \(\ell^T\). Then
\[
 \sigma y_i=\epsilon_\sigma\chi(\sigma)^{-\omega_i}y_i+O(\ell^{T-kb}),\qquad |\omega_i|\le k.
\]
Choose \(j\) with \(t=v(y_j)\) minimal. Taking ratios cancels the unknown unit \(\epsilon_\sigma\). After bringing the difference to a common denominator, the numerator has valuation at least \(T-kb+t\) and the denominator has valuation \(2t\). Apply part 3 to \(y_i/y_j\) for unequal weights, then multiply back by \(y_j\). This gives
\[
 v(y_i)\ge T-kb-5-\lfloor\log_\ell(2kd)\rfloor\qquad(\omega_i\ne\omega_j).
\]
Finally return to the original basis. The exterior powers of \(\operatorname{Ad}P\) and its inverse each cost at most \(kb\), so the total loss is bounded by
\(2kb+5+\lfloor\log_\ell(2kd)\rfloor\le1570h\).

\section*{5. What if there is a very long gap?}

Return to one or two factors. Write \(C_H\) for the closed commutator subgroup of \(H\) and \(\mathcal L\) for the intersection of \(V\) with the direct sum of the symplectic Lie algebras of the blocks. This is a saturated lattice of rank \(10s\). Consider the integral span
\[
 W=\operatorname{span}_O\log(C_H\cap(1+\ell^2 V))
   =\bigoplus_j\ell^{e_j}O w_j\subseteq\mathcal L .
\]
Here the \(w_j\) form a Smith basis of the whole lattice \(\mathcal L\), with exponents in nondecreasing order and \(+\infty\) for missing directions. In each block at least one generator of \(W\) has projection of valuation at most \(2h\). Otherwise \(U\) would commute on that block modulo \(\ell^{2h+1}\), contradicting the presence of \(\ell^h E_{12},\ell^h E_{21}\) in its span from part 2.

\subsection*{Turning a gap into approximate equations}

Set \(T=10^{6100}h\). If \(e_k\) is finite and \(e_{k+1}\ge e_k+T\), put \(A=\langle w_1,\ldots,w_k\rangle_O\). The entire group \(H\) preserves \(W\) by conjugation. Dividing out \(\ell^{e_j}\) column by column shows that \(A\bmod\ell^T\) is stable. In each block at least one of the chosen basis vectors has an entry of valuation at most \(2h\).

Put \(x=w_1\wedge\cdots\wedge w_k\) and \(Z_i=P_i\operatorname{diag}(0,0,1,1)P_i^{-1}\) on each block. In the weight basis the derivation \(D_Z\) induced on the exterior power by \(\operatorname{ad}Z\) multiplies coordinate \(i\) by \(\omega_i\). With \(j\) chosen as in part 4, we get
\[
 v(D_Zx-\omega_j x)\ge T-1600h .
\]
Extend the basis of \(A\) to an integral basis of \(V\). The wedge coordinates with exactly one factor in the complement recover the entries of \([Z,w_a]\bmod A\) for each \(a\) individually, up to sign. There is no division by \(k!\). Also, the semilinear action gives
\[
 \sigma(P_i^tJ_iP_i)=\chi(\sigma)^{-1}D_\sigma(P_i^tJ_iP_i)D_\sigma .
\]
By part 3 only pairings with weight sum one survive. Hence \(Z_i^tJ_i+J_iZ_i=J_i\).

\subsection*{Bringing in the global matrices}

Set \(m=16s\). By the span bound in part 2, we can choose \(m\) elements \(g_j\in U\) whose vectorizations form a matrix with determinant of valuation at most \(4hm\). Indeed, write the standard basis vectors multiplied by \(\ell^{4h}\) as integral combinations of elements of \(U\) and expand the determinant. Put \(X_j=\ell^{-2}\log g_j\). By Cayley--Hamilton, \(g_j=\exp(\ell^2X_j)\) lies in the integral span of \(I,X_j,\ldots,X_j^7\), since the total matrix size is at most eight and the span is closed. Expanding column by column gives a choice of \(0\le u_j\le7\) for which \(\det[\operatorname{vec}(X_j^{u_j})]_j\) still has valuation at most \(4hm\).

\section*{6. What can a calculation over the complex numbers tell us?}

First we need one more precision estimate. Every block of
\(\operatorname{Ad}(g_j)-1\) has valuation at least two. The block
from \(A\) to its chosen complement has valuation at least \(T\).
In the \(q\)-th power, every term contributing to that block must
cross from \(A\) to the complement at least once. Its valuation is
therefore at least \(T+2(q-1)\). Expanding the logarithm and dividing
by \(\ell^2\) gives
\[
 [X_j,A]\subseteq A+\ell^{T-2}V.
\]
Comparing a unit entry of \(J_i\) in the similitude equation gives
\(\mu(g_j)\equiv1\bmod\ell^2\). Taking logarithms in
\(g_j^\dagger=\mu(g_j)g_j^{-1}\) gives the equal-trace condition below.

\subsection*{Let the matrices vary and try to find a complex solution}

Take the alternating forms \(J_i\), the \(m\) tuples \(X_j\), one tuple
\(Z\), the \(k\) tuples \(w_j\), and a scalar \(z\) as variables.
We impose three sets of polynomial equations over \(\mathbf Z\).

First, the \(J_i\) are alternating. Within each \(X_j\), all blocks
have the same trace. Writing \(X,J,Z\) locally for individual blocks,
we require
\[
 2(X^tJ+JX)=\operatorname{tr}(X)J,\qquad
 Z^2=Z,\quad\operatorname{tr}Z=2,\quad Z^tJ+JZ=J.
\]
Each \(w_j\) satisfies the symplectic Lie algebra equations.

Second, for every \(Y\) among \(X_1,\ldots,X_m,Z\) and every \(w_j\),
impose \(x\wedge[Y,w_j]=0\), where \(x=w_1\wedge\cdots\wedge w_k\).
Only here do we replace approximate relations by exact equations.

Third, form \(f\) by multiplying the determinant of the columns
\(\operatorname{vec}(X_j^{u_j})\) from part 5, all the \(\det J_i\),
a minor of the basis matrix that was a unit, and one entry of low
valuation from the \(w_j\) in each block. Impose \(zf=1\). This
excludes spurious solutions in which a form degenerates or the span
of the \(w_j\) projects to zero in some block.

\subsection*{Where the proposed solution breaks down}

The determinant of the columns of powers is nonzero, so the unital
associative algebra generated by the \(X_j\) is the full direct sum
of matrix algebras. Thus the complex Lie algebra generated by the
\(X_j\) and \(Z\) acts irreducibly on each block. When there are two
blocks, the two representations are inequivalent.

Why must the solvable radical act by scalars? On each block, Lie's
theorem gives a common weight vector for the radical. Move this vector
along the exponential orbit of any element of the Lie algebra. Its
weight varies continuously in a finite set, so stays constant. The
common weight space is therefore invariant and by irreducibility
equals the whole block. The common similitude condition forces the
scalars on the two blocks to agree.

By \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L883-L921}{Goel's four-dimensional classification},
on each block the derived algebra is either the full symplectic algebra
or a principal \(\mathfrak{sl}_2\). In the symmetric cube representation,
an element of the latter plus a scalar has either one or four distinct
eigenvalues. The spectrum \(0,0,1,1\) of \(Z_i\) excludes this case.
If the two blocks were linked by the graph of an isomorphism, uniqueness
of the four-dimensional standard representation and the common action
of the center would give equivalent representations. Hence the derived
algebra is the full symplectic direct sum. Now \(A\), the span of the
\(w_j\) in the proposed solution, is an ideal with nonzero projection to
each simple summand. It must be the whole direct sum, contrary to \(k<10s\).

\section*{7. Which term costs the most in the integral identity?}

The absence of complex solutions is enough.
\href{https://mate.dm.uba.ar/~krick/KrPaSo01.pdf#page=2}{Theorem 1 of Krick, Pardo and Sombra}
gives a polynomial identity \(a_0=\sum_j G_jF_j\) over \(\mathbf Z\),
where \(a_0\) is a nonzero integer and the \(F_j\) are the equations
of part 6 written with zero on the right. We can evaluate this identity
directly at our approximate solution in \(\mathbf C_\ell\). There is
no need to transport the approximate solution to \(\mathbf C\).

\subsection*{Counting the variables and degrees again}

The worst case has \(m=32\) and \(k=19\). There are at most
\(32^2+19\cdot32+64+1=1697\) variables. The largest degree comes
from \(zf\) and is at most \(32\cdot7+8+19+2+1=254\).
Each exterior product has at most \(2^{32}\) coordinates, so the number
\(s_0\) of equations satisfies \(\log s_0<100\). The sum of the absolute
values of the coefficients of \(f\) is bounded by
\(32!\,4^{224}(4!)^2\,19!\). The remaining equations have smaller
bounds, giving logarithmic height \(H_0<10^4\).

Take \(N=1700\) and \(D_0=256\). The two bounds in the theorem give
\[
 \begin{aligned}
 \deg G_j&\le4ND_0^N,\\
 \log|a_0|&\le4N(N+1)D_0^N\big(H_0+\log s_0+(N+7)D_0\log(N+1)\big).
 \end{aligned}
\]
Rounding up, the degree bound has 4098 decimal digits and the bound
for \(v_\ell(a_0)\) has 4108. Both are therefore below \(10^{6000}\).
A \href{https://www.numdam.org/article/ASENS_2013_4_46_4_549_0.pdf#page=3}{2013 restatement}
gives the same constants. A different theorem further down that page
has additional restrictions.

\subsection*{Some coordinates of the approximate solution have denominators}

The largest potential loss comes from \(z=1/f\). At the original
matrices we have \(v(f)\le(4m+2+4)h\le134h\), so \(v(z)\ge-134h\).
Also \(v(Z)\ge-41h\). All remaining variables are integral. Evaluating
\(G_j\) costs at most \(134h\deg G_j\) levels of precision, and summing
costs no more. Combining the errors and denominators gives
\[
 v_\ell(a_0)\ge T-1600h-134h\,10^{6000}>10^{6000}.
\]
This contradiction rules out the gap, including the case of a first
missing direction. Starting at \(e_1\le2h\) and taking at most nineteen
steps gives \(W\supseteq\ell^{20T}\mathcal L\).

\aside{Only the existence and size of the integral identity enter this
argument. We have neither expanded those enormous polynomials nor run a
numerical calculation on any particular surface.}

\section*{8. How do we move just one factor using pairwise control?}

First pass from logarithms back to the group. Suppose the integral span
of the logarithms of group elements congruent to \(1\bmod\ell^2\)
contains \(\ell^u\mathcal L\). For each integral basis vector \(Y\),
express \(\ell^uY\) as an integral linear combination of these logarithms.
Multiply the coefficients by \(\ell^{u+2}\), take the corresponding
continuous powers of the group elements and multiply. The result is
\[
 1+\ell^{2u+2}Y\pmod{\ell^{2u+3}}.
\]
Each argument of the exponential has valuation at least \(u+4\), and
the terms of degree two and higher have valuation at least \(2u+7\).
Taking \(\ell\)-th powers advances one level at a time, and closedness
gives the full subgroup at depth \(2u+2\). From depth two on, the
logarithm and exponential are inverse on corresponding levels of the
integral symplectic group and its Lie lattice. For a pairing that is not unimodular
we can take adjoints over the fraction field. With \(u=20T\), the
closed commutator for each single factor and each pair contains the
corresponding product of congruence subgroups at depth \(n=50T\).

\subsection*{Eliminating the other factors one at a time}

For each \(j\ne i\), one can choose a lift that is the identity on
block \(j\) and arbitrary at the prescribed depth on block \(i\),
then take nested commutators. The depth cost of this approach grows
linearly with the number of factors.

Could we first make an operator that is scalar on block \(i\) and zero
on block \(j\)? That would open the way to interpolation in the
coordinates.

Let \(R'\) be the \(O\)-span of \(\operatorname{Ad}(\Delta_\ell)\)
acting on all \(r\) blocks, each with its own rank-ten integral
symplectic Lie lattice. To separate a pair, fix one block and let
\(\delta\le h\) be the largest valuation of an elementary divisor of
its form \(J\). The map \(Y\mapsto YJ\) identifies its Lie lattice
with \(M'\) in
\[
 M_0=\operatorname{Sym}_4(O)\subset M'=\{Y=Y^t:YJ\text{ is integral}\}
 \subset\ell^{-\delta}M_0.
\]
Put \(N_x=xx^tJ\). Lift each of \(1\pm\ell^nN_x\) paired with the
identity on the other block. Add the two adjoint actions and subtract
twice the identity. This gives zero on the other block and on the
chosen block gives
\[
 Y\longmapsto-2\ell^{2n}xx^t\lambda_x(Y),\qquad
 \lambda_x(Y)=x^tJYJx .
\]
Given primitive vectors \(x,y\), choose an intermediate \(z\) such that
both \(x^tJz\) and \(z^tJy\) have valuation at most \(\delta\).
Indeed, after dividing out the common factors of the coefficients of
each linear form, the two proper hyperplanes cannot cover the residue
vector space, even for \(\ell=2\). Composing the three operators for
\(x,z,y\) introduces the squares of the two pairings. We can scale
each square to \(\ell^{2\delta}\) by an integral factor. Up to an
overall sign this gives \(2^3\ell^{6n+4\delta}xx^t\lambda_y\).

\section*{9. A trick with ten-by-ten matrices}

Taking \(x\) to be a standard basis vector or a sum of two such vectors makes the matrices \(xx^t\) span \(M_0\). Polarization gives twice each entry of \(JYJ\). Clearing denominators in the two copies of \(J^{-1}\), we see that the \(O\)-span of the \(\lambda_y\) contains \(2\ell^{2\delta}M_0^\vee\). We also have \(\operatorname{End}(M')\subseteq\ell^{-\delta}\operatorname{End}(M_0)\). Thus
\[
 b'=6n+10h+10
\]
suffices to ensure that any two-block projection of \(R'\) contains \((\ell^{b'}X,0)\) for every integral ten-by-ten matrix \(X\). We know nothing yet about the other coordinates of a lift.

\subsection*{Making even the unknown matrices scalar}

We use \href{https://www.sciencedirect.com/science/article/pii/0021869372900506}{Formanek's idea of a central polynomial}. For each pair of permutations \(\sigma,\tau\) of \(0,\ldots,9\), take the word
\[
 X^{\sigma(0)}
 \left(\prod_{j=1}^{9}Y X^{\sigma(j)+\tau(j-1)}\right)Y X^{\tau(9)} .
\]
Sum these words with weights \(\operatorname{sgn}(\sigma)\operatorname{sgn}(\tau)\).

First suppose \(X\) is diagonal. Each path of length ten contributes two Vandermonde determinants, one on the first ten vertices and one on the last ten. For both to be nonzero, the path must visit every vertex once and return to its starting point. Rotating the starting point changes neither the product of the entries of \(Y\) around the cycle nor the product of the two determinants. The result is therefore scalar. Conjugation and the density of matrices with distinct eigenvalues over an algebraic closure in characteristic zero remove the diagonal assumption.

Choose two elements of \(R'\) whose \(i\)-th blocks are \(\ell^{b'}\operatorname{diag}(0,\ldots,9)\) and \(\ell^{b'}\) times the permutation matrix of a ten-cycle, respectively, and whose \(j\)-th blocks are both zero. Evaluating the polynomial gives a scalar in every block, including the unknown ones. Identifying tuples of scalars with \(O^r\), we obtain \(z_{ij}\in R'\cap O^r\) with values at \(i,j\) given by
\[
 -\ell^{100b'}\left(\prod_{a=1}^{9}a!\right)^2,\qquad 0 .
\]
Write \(c'\) for the valuation of the first value. The squared factorial product contributes an extra \(60,26,10,6\) levels at \(\ell=2,3,5,7\), respectively. Working over these small residue fields from the outset would lose the separation.

\aside{A sign check\quad For each of the ten starting points, passing from the first ten vertices to the last ten applies a ten-cycle. It is an odd permutation, so the product is the negative of a square.}

\section*{10. What does it cost to extract one digit?}

Here is a caution worth keeping in mind. For \(c'>0\), set
\[
 R_0=\{(a,b)\in O^2:a\equiv b\bmod\ell^{c'}\},\qquad z=(\ell^{c'},0).
\]
We have \(z\in R_0\), yet evaluating \(\binom{z}{\ell^{c'}}\) coordinatewise gives \((1,0)\notin R_0\). Even in two coordinates, integer-valued polynomials need not preserve an \(O\)-subalgebra.

\subsection*{Clearing denominators first}

Put \(w_{ij}=\binom{z_{ij}}{\ell^{c'}}\). By Lucas's congruence and continuity, reduction modulo \(\ell\) reads off the digit at position \(c'\), counting from zero. This separates blocks \(i\) and \(j\). All we know initially is that \(w_{ij}\in O^r\). Fortunately,
\[
 t=v_\ell((\ell^{c'})!)=\frac{\ell^{c'}-1}{\ell-1},
 \qquad \ell^t w_{ij}\in R' .
\]
Together these digits give \(r\) distinct points over \(\mathbf F_\ell\). Scan the monomials in graded lexicographic order, retaining each whose evaluation vector is independent of those already retained. Interpolation of point indicators shows that we obtain a basis. Multiplying a skipped monomial by any monomial gives another skipped monomial, since the same relation expresses its evaluation in terms of earlier ones. Thus the chosen monomials are closed under taking divisors.

For a chosen \(X^\alpha\), the identity \(X_i^\ell=X_i\) on these points implies \(\alpha_i\le\ell-1\). Counting its divisors gives \(\prod_i(1+\alpha_i)\le r\). Concavity of the logarithm now gives
\[
 |\alpha|\le (\ell-1)\sum_i\log_\ell(1+\alpha_i)
 \le(\ell-1)\log_\ell r,\qquad D_r=\lfloor(\ell-1)\log_\ell r\rfloor .
\]
Relabel the \(w_{ij}\) as \(w_j\). The evaluation matrix lifted using these \(w_j\) has unit determinant. After scaling by \(\ell^{tD_r}\), each column takes the form
\[
 \ell^{t(D_r-|\alpha|)}\prod_j(\ell^t w_j)^{\alpha_j}\in R' .
\]
Hence \(\ell^{tD_r}O^r\subset R'\).

\subsection*{Isolating a single coordinate}

The span of logarithms at depth two in the full product is an \(R'\)-module. Lift a depth-\(n\) element in one block and raise the lift to the power \(|\mathrm{GL}_4(O/\ell^2)|\). This puts every block at depth at least two and costs \(16+6=22\) in valuation. We can now apply the scalar selectors above to isolate each block and return to the group as in part 8. Thus we may take the joint depth
\[
 N_\ell=2(n+22+tD_r)+2 .
\]
For a single block we can simply set the interpolation cost \(tD_r\) equal to zero.

\section*{11. Putting the primes back together}

Where do the large primes start? Combining \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L214-L290}{Goel's Lemma 2.7 and the case analysis in its proof}, \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L606-L617}{Corollary 4.5} and Project 01 gives the cutoff
\[
 B=\max\{5,X(d),1+2\cdot3840\,d\,|\mathrm{GL}_4(\mathbf F_3)|\}.
\]
Write \(V_0=A[\ell]\). For \(\ell>B\), the stable subgroup image bound and the finite-level Tate bound give irreducibility and a scalar centralizer, respectively, since the required multipliers are smaller than \(\ell\). After removing the common power of \(\ell\), the alternating form is nonzero modulo \(\ell\), so its radical must vanish. For a nontrivial quadratic character \(\chi\), we have \(\operatorname{Hom}_K(A,A^\chi)=0\). The same Tate bound therefore rules out a quadratic self-twist of \(V_0\).

If an index-two subgroup stabilizes a nonzero proper subspace \(W_0\), take \(g\) outside the subgroup. Irreducibility gives \(V_0=W_0\oplus gW_0\). Acting by opposite signs on the summands gives a self-twist. A nonscalar operator \(L\) commuting with the subgroup would likewise yield a nonzero self-twist \(L-gLg^{-1}\). In the quadratic-form case of Lemma 2.7 where index four is needed, if \(J^{-1}Q\) transforms by a character of order four, simply square it. Corollary 4.5 excludes the principal \(\mathfrak{sl}_2\) case. If the projective image had order at most \(3840\), the image over the extension cut out by the projective representation would be scalar, again contradicting that corollary.

\subsection*{At a single large prime}

For \(\ell>B\) each residual block contains the full symplectic group. If the joint residual commutator were smaller than the full product, \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L763-L815}{Goel's large-prime argument} would give two projectively conjugate blocks. The common multiplier forces the linear representations to differ, up to conjugacy, by at most a quadratic character. Twist one block accordingly and apply finite-level Tate over the base field. This contradicts the vanishing of the geometric homomorphism group.

Once the residual commutator is full, lift a symplectic transvection \(1+N\) supported in a single block and take the \(\ell\)-th power. The result is \(1+\ell N\) modulo \(\ell^2\). Indeed, we may lift \(N\) with \(N^2=0\), so summing the terms linear in the lifting error uses only \(\sum_{j=0}^{\ell-1}j^a\equiv0\bmod\ell\) for \(0\le a\le2\). These directions span the symplectic Lie algebra, and successive powering gives the full group.

\subsection*{Separating the small primes}

Let \(E\) be the least common multiple of the orders \(|\mathrm{GL}_4(\mathbf F_q)|\) for primes \(q\le B\). Lift a depth-\(N_\ell\) element at one small prime to the joint projection of \(\Delta\) at all small primes. Taking its \(E\)-th power puts every block in its first congruence kernel. These kernels are pro-\(q\) groups for distinct primes \(q\). Taking powers chosen by the Chinese remainder theorem and passing to the limit separates them one at a time. We may therefore take
\[
 M=\prod_{\ell\le B,\ \ell\ {\rm prime}}\ell^{\,N_\ell+v_\ell(E)} .
\]

Now add the large primes in increasing order. For an earlier prime \(q<\ell\) we have \(v_\ell(|\mathrm{GL}_4(\mathbf F_q)|)\le1\). Indeed \(q+1<\ell\), and \(q^2+1\) and \(q^2+q+1\) are coprime and both smaller than \(\ell^2\). Taking kernels one four-dimensional coordinate at a time shows that each nonabelian simple composition factor of a finite quotient of the earlier joint image comes from a single residual block. The new group is perfect, and its only possible finite simple quotient is \(\mathrm{PSp}_4(\mathbf F_\ell)\), whose order is divisible by \(\ell^4\). There is no common nontrivial finite simple quotient. Apply Goursat's lemma at each step and pass to the inverse limit.

\section*{12. Can we save the logarithm?}

Take \(r=2^k\) and label copies of the standard symplectic group by the vertices of the Boolean cube. Fix \(m\ge3\). For each element \(g\) of the depth-\(m\) subgroup and each coordinate \(j\), include both the constant function \(g\) and the function \(x\mapsto g^{x_j}\). Take the closed subgroup generated by these functions. Any two vertices differ in some digit, so the projection to any two blocks is precisely the product of the two depth-\(m\) subgroups.

In the unique multilinear expansion of each matrix-valued function in this group, the coefficient of \(x_I=\prod_{j\in I}x_j\) is divisible by \(\ell^{m|I|}\). This holds for the generators and their inverses. The relation \(x_Ix_J=x_{I\cup J}\) preserves the divisibility under multiplication, and it persists under limits. For a transvection of exact depth \(u\) supported only at the all-ones vertex, the top coefficient has valuation \(u\). Thus
\[
 u\ge mk=m\log_2 r .
\]
Even on the product of the one-parameter transvection groups in a fixed primitive direction, the intersection with our subgroup has index at least \(\ell^{mk2^{k-1}}\). Indeed, M\"obius inversion on the Boolean lattice is invertible over \(O\), and \(\sum_I |I|=k2^{k-1}\). So pairwise control alone cannot in general remove the logarithmic loss in depth for abstract closed subgroups. We have no realization of this example as a Galois image of abelian surfaces.

\subsection*{Keeping track of the parameters}

In part 9, \(n\) and \(c'\) are both \(O(1+\log_\ell d)\), with constants involving a fixed Ackermann number. Thus \(\ell^{c'}\le(\ell d)^{C_1}\) and \(B\le(2d)^{C_2}\). Substitution in the finite product of part 11 gives the bound in part 1. The common multiplier image has index at most \(d\), so \([\mathcal G:\Gamma]\le d M^{16r}\). This controls the growth rate. The absolute constants are enormous.

\subsection*{Scope of the checks}

In addition to the arguments above, the AI used integer arithmetic to test \(300\) choices of cyclotomic and twist parameters, \(900\) instances of the intermediate-vector conditions, and interpolation ranks for all \(766\) nonempty subsets of \(\mathbf F_2^3\) and \(\mathbf F_3^2\) combined. These small tests were designed to catch errors. The \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/01-torsion-lang-silverman-shafarevich/index.html}{MIT verification record} for the inputs does not cover the deductions in these notes. We have not reproved Goel's local classification input, formalized the present deductions in Lean, or established priority.

\aside{An open question\quad Can arithmetic rule out this kind of dependence on the Boolean cube? If so, the group-theoretic lower bound would still hold, but genuine Galois images might admit a shallower joint level.}

\clearpage\section*{13. Sources and a note on how these pages were made}

\subsection*{Where the question and constants come from}

Start with Dave Goel, \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex}{\emph{Serre's Uniformity Question for Abelian Surfaces}}, v3, 18 December 2026. Compare \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L704-L734}{Theorem B} with the \href{https://github.com/david44hello/paper_serre-uniformity-abelian-surfaces/blob/8cc4a246b58c92cd3396a450f2d328b12ee41e73/paper/serre_uniformity_abelian_surfaces_v3.tex#L817-L961}{compactness argument at a fixed prime}. We use his local classification and large-prime argument and work out a joint congruence level.

Project 01 in part 2 refers to \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/01-torsion-lang-silverman-shafarevich/index.html}{the first project of Alp\"oge, Anonymous and Claude}. Here are the \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/UniformTorsionBounds/TorsionConjecture.lean#L109-L116}{uniform bounds}, the \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/UniformTorsionBounds/GeometricPoint.lean#L42-L75}{quantifiers in their individual components} and the \href{https://github.com/AndrewVSutherland/alpoge-anon-claude/blob/91ea0fd91b5fa65ae27c3b5a743ea0b3a856fb14/projects/01-torsion-lang-silverman-shafarevich/src/P/EffectiveAbelianVarieties/AbelianVarietyFoundations/IsRiemannForm.lean#L9}{constants}. We take \(g=2\). The degree bound for the field in part 2 differs from the one in part 11. In the finite-level Tate statement, additivity and equivariance are required on torsion points, so the map can be extended by zero elsewhere.

\subsection*{References for the three questions}

In parts 3 and 4 we use the zeroth layer of \href{https://www.numdam.org/item/10.5802/aif.2548.pdf#page=3}{J. Le Borgne, Theorem 1.7} (2010) for a quantitative form of Ax's approximation theorem. For the Hodge--Tate decomposition see O. Brinon and B. Conrad, \href{https://math.stanford.edu/~conrad/papers/notes.pdf#page=13}{\emph{CMI Summer School Notes on \(p\)-adic Hodge Theory}, Theorem 2.2.3}.

For part 7 see T. Krick, L. M. Pardo and M. Sombra, \href{https://mate.dm.uba.ar/~krick/KrPaSo01.pdf#page=2}{\emph{Sharp estimates for the arithmetic Nullstellensatz}} (2001), Theorem 1. We need both the bound on the integer and the degree bound for the multipliers.

For parts 8--10 see E. Formanek, \href{https://www.sciencedirect.com/science/article/pii/0021869372900506}{\emph{Central polynomials for matrix rings}} (1972). To compare ways of going from pairs to products, see the nested commutators for \(\mathrm{SL}_2\) in \href{https://arxiv.org/abs/1501.04600}{D. Lombardo, \emph{An explicit open image theorem for products of elliptic curves}, Section 3}.

For related explicit bounds see \href{https://arxiv.org/abs/2212.11472}{Mayle and Wang, arXiv:2212.11472, Theorem 1.1} and \href{https://arxiv.org/abs/1411.1703}{Lombardo, arXiv:1411.1703, Theorems 1.3 and 1.4}. In comparing these estimates it is worth tracking which invariants of the field and the abelian varieties occur.

\aside{Huimin Zheng initiated the investigation and specified the steps to scrutinize. OpenAI Codex and AI subagents developed the arguments, searched the literature, wrote and translated the notes, ran computations, and cross-checked the reasoning. The first-person plural is a narrative convention. At submission no part has been checked and understood by a human. The deductions in these notes have not been formalized in Lean.}
\end{document}